\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,xcolor,microtype,fancyhdr}
\definecolor{ink}{RGB}{22,67,86}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={A cyclic energy estimate for five-uniform hypergraphs}]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\newcommand{\e}{\mathrm e}
\newcommand{\cost}{\mathcal E}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}
\title{A cyclic energy estimate for\\five-uniform hypergraphs}
\author{Xiru An (dawncx0825)\\[2pt]\small Erd\H{o}s problem 1075 \quad $\cdot$ \quad JSP-000894}
\date{}
\hypersetup{pdfauthor={Xiru An (dawncx0825)}}
\begin{document}
\maketitle
\begin{abstract}
We give a direct bound on the induced edge counts of a cyclic construction for Erd\H{o}s problem 1075. A potential on two alternating rows controls the loss along the entire cycle. Comparing each entry with a light entry gives an error of at most $1/n$ in the density coefficient for a cycle of length $n$. An integral choice of class sizes yields a strict excess over the balanced five-partite count on every positive multiple of $15n$. These two estimates disprove the proposed universal density jump. We include the finite counting argument and the scalar inequalities used in the Lean proof.
\end{abstract}

\section{The order of the choices}
For a family $H$ of distinct $r$-element sets write
$\e_H(S)=|\{E\in H:E\subseteq S\}|$. Erd\H{o}s problem 1075
\cite{problem,fc} asks whether for every $r\ge3$ there exists $c>r^{-r}$
such that the following holds. Given any $\varepsilon>0$, there is an
integer function $m(N)\to\infty$ such that, for every large $N$, every
$r$-graph with at least $(1+\varepsilon)(N/r)^r$ edges has a set $S$
of size $m(N)$ with $\e_H(S)\ge c|S|^r$.

\begin{theorem}\label{th}
For all integers $n,k\ge1$ there is a five-uniform hypergraph on
$N=15nk$ vertices with
\[
 |H|=(3nk)^5+2n^2 k^5,\qquad
 \e_H(S)\le (1/3125+1/n)|S|^5\quad\text{for every }S.
\]
Consequently the answer to the question is negative.
\end{theorem}

Indeed, given $c>1/3125$, choose $n>1/(c-1/3125)$ and fix
$\varepsilon=(3n)^{-5}$. The required edge count is then $(3nk)^5+k^5$.
For any proposed $m$, take $k$ large enough that $m(15nk)\ge1$ and
$15nk$ exceeds the threshold in the question. The theorem rules out
every nonempty $S$ of the requested density. Only this unbounded
sequence of orders is needed.

We adapt the cyclic template, potential and cubic loss estimate
of \cite{template} to a closed cycle.
The entire error comes from the weight of one entry. The final
degree-five estimate follows by testing the two endpoints of a linear
function, without dividing by the mass of either row.

\section{Counting with disjoint slots}
Take $n$ classes $X_i$, $n$ classes $Y_i$, with indices read modulo
$n$, and seven further classes $W,U,V,C,D_1,D_2,D_3$. They partition
the vertex set, and some may be empty. Write $\mathcal D=\bigcup_jD_j$.
For each row of the following table, choose one vertex independently
from each of its five slots. Use the resulting unordered set as an edge.
\[
\begin{array}{c@{\quad}ccccc}
\toprule
\text{row}&1&2&3&4&5\\
\midrule
 L_i&W&U&X_i&Y_i\cup C&\mathcal D\cup\bigcup_{j\ne i}Y_j\\
 R_i&W&V&Y_i&X_{i+1}\cup C&\mathcal D\cup\bigcup_{j\ne i+1}X_j\\
 *&U&V&D_1&D_2&D_3\\
\bottomrule
\end{array}
\]

\begin{lemma}\label{count}
Let $a_i,b_i,w,u,v,p,d_j$ denote the numbers of vertices of $S$ in
$X_i,Y_i,W,U,V,C,D_j$, respectively. Put
\[
 A=\sum_{i<n}a_i,\qquad B=\sum_{i<n}b_i,\qquad D=d_1+d_2+d_3,
 \qquad t=A+B+p+D .
\]
Then $|S|=w+u+v+t$ and
\begin{align}
 F&=\sum_{i<n}a_i(b_i+p)(B+D-b_i),\notag\\
 G&=\sum_{i<n}b_i(a_{i+1}+p)(A+D-a_{i+1}),\notag\\
 \e_H(S)&=w(uF+vG)+uvd_1d_2d_3 .\label{score}
\end{align}
\end{lemma}
\begin{proof}
Each row has pairwise disjoint slots. The intersections with $W,U,V$
identify the type of row. Within the left type exactly one vertex
belongs to an $X$ class, so the index is recovered. The right type
uses the unique $Y$ class. Once the row is known, intersecting the
edge with its five slots recovers the ordered choices. Thus the list
of choices maps injectively to edges. Restricting all slots to $S$
gives exactly the lists whose edges are contained in $S$. The product
rule within each row and addition over rows give \eqref{score}.
The formula for $|S|$ follows by partitioning $S$ into its classes.
\end{proof}

For the full vertex set choose $a_i=b_i=3k$, $w=3nk$, $u=nk$,
$v=2nk$, $p=3(n-1)k$, and $d_1=d_2=d_3=k$. These sizes sum to $15nk$,
so they may be realized by partitioning a labelled set of that order.
In both sums the last two factors are each $3nk$. Hence
$F=G=(3nk)^3$, and the first term of \eqref{score} equals $(3nk)^5$.
The final row contributes $2n^2k^5$. This proves the first assertion
of Theorem~\ref{th}. We now allow all the weights to be arbitrary
nonnegative reals.

\section{A potential on the closed cycle}
Write $a_n=a_0$. Given $0\le s\le1$ and parameters $\alpha,\beta$, set
\[
 L_i=s a_i(b_i-\beta)^2,\quad
 R_i=(1-s)b_i(a_{i+1}-\alpha)^2,\quad
 \cost=\sum_{i<n}(L_i+R_i).
\]
The letters $L_i,R_i$ now denote the costs associated with the two rows.

\begin{lemma}\label{osc}
Let $P_n=P_0$, and suppose $P_i\le Q_i\le P_{i+1}+r_i$ with
$r_i\ge0$ for $0\le i<n$. Then for any $i,k<n$,
\[
 Q_i\le P_k+\sum_{j<n}r_j .
\]
\end{lemma}
\begin{proof}
Put $C_i=\sum_{j<i}r_j$. Both $C_i$ and $P_i+C_i$ are nondecreasing.
Also $Q_i+C_i\le P_{i+1}+C_{i+1}$. If $i+1\le k$, the latter is
at most $P_k+C_k$. If $k\le i$, it is at most $P_0+C_n$, and
$P_0\le P_k+C_k\le P_k+C_i$. Both cases give the assertion.
\end{proof}

For $x\ge0$ put $\phi(x)=x-x^2/2$ for $x\le1$ and $\phi(x)=1/2$
otherwise. Then $\phi(x)\le x$, and $\phi(x)\ge2/9$ if $x\ge1/3$.
For $x,y\ge0$,
\begin{equation}\label{ramp}
 \phi(x)-\phi(y)\le x(1-y)^2 .
\end{equation}
For $y\ge1$ the left side is nonpositive. For $y\le1\le x$ it is
$(1-y)^2/2$. For $x,y\le1$ twice the difference between the right and
left sides equals
$(x-2y+y^2)^2+y(1-y)^2(2-y)\ge0$.

\begin{lemma}\label{circuit}
Suppose $0<\alpha,\beta\le t/2$, $A+B\ge t/4$, and
\[
 0\le M\le\min\{s\alpha\beta^2,(1-s)\beta\alpha^2\}.
\]
Then $\cost+t^3/n\ge2M/9$.
\end{lemma}
\begin{proof}
Put $P_i=M\phi(a_i/\alpha)$ and $Q_i=M\phi(b_i/\beta)+L_i$.
Applying \eqref{ramp} to $a_i/\alpha,b_i/\beta$ gives
$P_i\le Q_i$, since the factor $M/(\alpha\beta^2)$ is at most $s$.
Applying it to $b_i/\beta,a_{i+1}/\alpha$ gives
$Q_i\le P_{i+1}+L_i+R_i$. Choose $k$ with $a_k\le A/n\le t/n$.
Then
\[
 P_k\le M a_k/\alpha\le s\beta^2 a_k\le t^3/n .
\]
Lemma~\ref{osc} bounds every $Q_i$ by $\cost+t^3/n$. If some
$a_i/\alpha$ or $b_i/\beta$ is at least $1/3$, the corresponding
$Q_i$ is at least $2M/9$.

In the remaining case $(b_i-\beta)^2\ge4\beta^2/9$ and
$(a_{i+1}-\alpha)^2\ge4\alpha^2/9$, including the wrap at $n$.
As $ts\beta^2\ge2M$ and $t(1-s)\alpha^2\ge2M$, summing gives
$t\cost\ge8M(A+B)/9\ge2Mt/9$. Here $t>0$.
\end{proof}

\section{Paying for the last row}
\begin{prop}\label{cubic}
For all the weights in Lemma~\ref{count} and $0\le s\le1$,
\[
 sF+(1-s)G\le t^3/27-s(1-s)D^3/10+t^3/n .
\]
\end{prop}
\begin{proof}
Take $\alpha=(A+D-p)/2$ and $\beta=(B+D-p)/2$, which may for
now have either sign. Put $L=|A-t/3|+|B-t/3|$. Since the two factors
in $(b_i+p)(B+D-b_i)$ sum to $t-A$, their product is
$(t-A)^2/4-(b_i-\beta)^2$. The same identity for the other row gives
\begin{align*}
 t^3/27-sF-(1-s)G
 &=\cost+\tfrac{s}{4}(A-t/3)^2(4t/3-A)\\
 &\hspace{12mm}+\tfrac{1-s}{4}(B-t/3)^2(4t/3-B).
\end{align*}
Both final linear factors are at least $t/3+D\ge4D/3$.
For $x=|A-t/3|$ and $y=|B-t/3|$,
\[
 sx^2+(1-s)y^2-s(1-s)(x+y)^2=(sx-(1-s)y)^2 .
\]
Thus the deficit is at least $\cost+s(1-s)DL^2/3$.
If $20L\ge11D$, then $DL^2/3\ge121D^3/1200\ge D^3/10$, which suffices.

Suppose $20L<11D$. We have
$2t/3-L\le A+B\le t-D$, so $D\le t/3+L< t/3+11D/20$.
Hence $D<20t/27$ and $A+B>7t/27>t/4$.
Writing $m=D-L>0$, we have
\[
 \alpha=D+(A-t/3)+(B-t/3)/2\ge m,\qquad
 \beta=D+(B-t/3)+(A-t/3)/2\ge m .
\]
Both parameters are at most $t/2$. Lemma~\ref{circuit} therefore applies
with $M=s(1-s)m^3$. Adding the error $t^3/n$ to the deficit gives
at least $s(1-s)(DL^2/3+2m^3/9)$. To finish, substitute $D=L+m$ and
expand
\begin{align*}
 90\left(\frac{DL^2}{3}+\frac{2m^3}{9}-\frac{D^3}{10}\right)
 &=21(L-3m/5)^2(L+6m/5)\\
 &\quad+3m(L-18m/25)^2+233m^3/625\ge0 .
\end{align*}
\end{proof}

\section{Two endpoint inequalities}
Let $q=u+v$ and $r=w+q+t$. Choose $s$ with $u=qs$ and $v=q(1-s)$,
taking $s=0$ when $q=0$. Put $e=s(1-s)D^3$, so $0\le e\le t^3/4$.
The arithmetic--geometric mean inequality gives $d_1d_2d_3\le D^3/27$.
Using Proposition~\ref{cubic} in \eqref{score} yields
\[
 \e_H(S)\le wq(t^3/27-e/10)+q^2e/27+wqt^3/n .
\]
The last term is at most $r^5/n$. The other terms are affine in $e$.
At $e=0$ their sum is $wqt^3/27\le(r/5)^5$, by applying AM--GM
to $w,q,t/3,t/3,t/3$. At $e=t^3/4$ it is
\[
 \frac{13}{40}\frac{wqt^3}{27}+\frac{q^2t^3}{108}
 \le \frac{13w(q+t)^4}{40\cdot256}+\frac{(q+t)^5}{3125}
 \le \frac{(w+q+t)^5}{3125}.
\]
For the first inequality use AM--GM on $q,t/3,t/3,t/3$ and on
$q/2,q/2,t/3,t/3,t/3$. For the second,
$13/(40\cdot256)\le5/3125$, so the constant and linear terms of the
binomial expansion in $w$ suffice. This proves the local bound of
Theorem~\ref{th}, including $t=0$ and $q=0$.

The formal proof checks the AM--GM steps by polynomial identities.
For example, for the last two products the nonnegative remainders are
\begin{align*}
 27(q+t)^4-256qt^3&=(3q-t)^2(27t^2+14qt+3q^2),\\
 108(q+t)^5-3125q^2t^3&=(3q-2t)^2(27t^3+216qt^2+76q^2t+12q^3).
\end{align*}
For three factors $x,y,z$ one first uses $4xy\le(x+y)^2$ and then
$4(z+b)^3-27zb^2=(2z-b)^2(4b+z)$ with $b=x+y$.

\section*{Correspondence with Lean}
The implementation uses a direct census of the five slots and the closed
cycle estimate of Lemma~\ref{circuit}. The table uses the namespace \code{Wheel}
except in the last row.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical step & Declarations\\\midrule
List recovery and induced counts & \code{recover}, \code{uniform}, \code{evaluate}, \code{score_eq}\\
Potential comparison & \code{oscillation}, \code{ramp_move}, \code{circuit}\\
Cubic bound & \code{balance}, \code{rescue}, \code{loss}, \code{cubic}\\
Two endpoint tests & \code{ends}, \code{interpolate}, \code{bound}, \code{capacity}\\
Theorem~\ref{th} & \code{colours}, \code{order}, \code{surplus}, \code{construct}\\
Negation of the universal statement & \code{Erdos1075.erdos_1075}\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Lean proof.} \href{https://github.com/dawncx0825/JSP000894-hypergraph-jump-palomar/blob/316a7ef10a59b006058f2e615bbbee2e153417b9/Answer.lean}{\texttt{StatementReview.solve1075}} passed \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/50752883585}{Palomar mechanical verification} on 21 December 2026. The verified target is the negation of the universal assertion. Xiru An directed the formalization and exposition. OpenAI Codex generated the Lean code and manuscript under that direction.

\end{document}